\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Gentzen's Propositional Sequent Calculus (G3cp) and Cut Elimination: A Self-Contained Formalization in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{SequentCutElim.lean}, namespace \texttt{SequentCutElim}) of Gentzen's contraction-free, weakening-free sequent calculus \textbf{G3cp} for classical propositional logic and its cut-elimination theorem (Hauptsatz). Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) propositional formulas with connective size, depth rank, binary connective cost (establishing $|A| = 2\,\mathrm{cost}(A) + 1$), and transitive subformula closure, together with finite-multiset sequents represented as lists modulo \texttt{List.Perm}; (ii) the parameterized derivation relation \texttt{DerivC c h Gamma Delta} with strict cut-rank bound $c$ (so $c = 0$ is strictly cut-free) and explicit height bound $h$, plus height- and cut-rank-preserving admissibility of exchange, weakening, contraction, subset monotonicity, and generalized identity axioms $A \vdash A$ at exact height $2\,\mathrm{rank}(A)$; (iii) height- and cut-rank-preserving inversion lemmas for all connectives ($\land$, $\lor$, $\to$, on both left and right) and right-$\bot$ elimination; (iv) the syntactic Gentzen Hauptsatz by explicit rank and height induction, proving linear height growth $h_1 + h_2$ for atomic cut elimination, single-cut elimination at height $h_1 + h_2 + 2$, single-step cut-rank reduction from $c+1$ to $c$ within height $4^h$, full cut elimination within the iterated base-4 exponential bound \texttt{iter4 c h}, and multiplicative cut admissibility; (v) the subformula property corollary via \texttt{SubformulaDeriv}, the pure-atom sharing theorem, and purely syntactic consistency ($\not\vdash \emptyset$, $\not\vdash \bot$, $\not\vdash p$); and (vi) Boolean valuation semantics, soundness of \textbf{G3cp}+\textbf{cut}, constructive completeness of cut-free \textbf{G3cp} within exact connective-cost height bound $\mathrm{listCost}(\Gamma) + \mathrm{listCost}(\Delta)$, a verified computable decision procedure \texttt{isProvable}, and classical tautology derivations (excluded middle, Peirce's law, double negation elimination, contraposition, and De Morgan's laws). All 39 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (2 axiom-free, 5 using only \texttt{propext}, and 32 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}

Gentzen's Hauptsatz (cut-elimination theorem) \cite{gentzen1935} is the foundational theorem of structural proof theory. In its modern contraction-free, weakening-free formulation \textbf{G3cp} due to Kleene, Dragalin, Troelstra--Schwichtenberg \cite{troelstra2000}, and Negri--von Plato \cite{negri2001}, all structural rules---exchange, weakening, and contraction---and all connective inversion lemmas are admissible in a height-preserving manner. As a consequence, cut elimination admits a remarkably direct syntactic proof by explicit induction on cut-formula size and derivation height, immediately yielding the subformula property and syntactic consistency.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{SequentCutElim.lean}, 2{,}130 lines, 98{,}338 bytes, namespace \texttt{SequentCutElim}). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 39 declarations are archived in \texttt{anc/verification.log}.

\section{Formulas, Subformulas, and Multiset Sequents}

\begin{definition}[Propositional Formulas]
The type \texttt{Formula} is inductively generated by propositional atoms $p \in \mathbb{N}$ (\texttt{.atom p}), falsum $\bot$ (\texttt{.bot}), conjunction $A \land B$ (\texttt{.conj A B}), disjunction $A \lor B$ (\texttt{.disj A B}), and implication $A \to B$ (\texttt{.impl A B}). Negation and verum are defined as abbreviations $\neg A := A \to \bot$ (\texttt{Formula.neg}) and $\top := \bot \to \bot$ (\texttt{Formula.top}).
\end{definition}

We equip formulas with three structural complexity measures:
\begin{itemize}
\item \emph{Size} $|A|$ (\texttt{Formula.size}): $|\mathrm{atom}\,p| = |\bot| = 1$, and $|A \circ B| = |A| + |B| + 1$ for $\circ \in \{\land, \lor, \to\}$.
\item \emph{Rank} $\mathrm{rank}(A)$ (\texttt{Formula.rank}): $\mathrm{rank}(\mathrm{atom}\,p) = \mathrm{rank}(\bot) = 0$, and $\mathrm{rank}(A \circ B) = \max(\mathrm{rank}(A), \mathrm{rank}(B)) + 1$.
\item \emph{Cost} $\mathrm{cost}(A)$ (\texttt{Formula.cost}): count of binary connectives, with $\mathrm{cost}(\mathrm{atom}\,p) = \mathrm{cost}(\bot) = 0$ and $\mathrm{cost}(A \circ B) = \mathrm{cost}(A) + \mathrm{cost}(B) + 1$.
\end{itemize}
Structural induction yields $0 < |A|$ (\texttt{Formula.size\_pos}) and the binary-tree node identity
\[
|A| = 2\,\mathrm{cost}(A) + 1 \qquad (\texttt{Formula.size\_eq\_two\_cost\_succ}).
\]
The subformula list \texttt{Formula.subformulas} satisfies reflexivity (\texttt{mem\_subformulas\_self}), inclusion of immediate subformulas for each binary connective, and transitivity (\texttt{subformulas\_trans}).

Sequents $\Gamma \vdash \Delta$ are represented as pairs of lists \texttt{List Formula} treated modulo Lean's core list permutation relation \texttt{List.Perm}, giving exact finite multiset semantics without importing Mathlib. To remain completely self-contained with zero imports, we define a constructive list deduplicator \texttt{dedupList} with verified membership (\texttt{mem\_dedupList}) and duplicate-freeness (\texttt{nodup\_dedupList}), together with permutation-splitting helpers (\texttt{perm\_split\_ne}, \texttt{perm\_dup\_split\_ne}, and \texttt{subset\_nodup\_exists\_perm\_append}).

\section{The Calculus \textbf{G3cp} with Explicit Cut-Rank and Height Bounds}

We formalize derivability as an indexed inductive family \texttt{DerivC c h Gamma Delta : Prop}, expressing that $\Gamma \vdash \Delta$ is derivable in \textbf{G3cp}+\textbf{cut} with:
\begin{itemize}
\item strict cut-rank bound $c$: every cut formula $A$ satisfies $|A| < c$ (so $c = 0$ forbids all cuts, i.e., \textbf{G3cp} is strictly cut-free);
\item height bound $h$: every rule premise has height strictly less than the conclusion height.
\end{itemize}
Each logical rule embeds \texttt{List.Perm} directly in its conclusion so that exchange incurs zero height penalty:
\begin{align*}
\frac{}{p, \Gamma \vdash \Delta, p}\;(\texttt{axAtom})
&\qquad
\frac{}{\bot, \Gamma \vdash \Delta}\;(\texttt{axBot})
\\[6pt]
\frac{A, B, \Gamma \vdash \Delta}{A \land B, \Gamma \vdash \Delta}\;(\texttt{conjL})
&\qquad
\frac{\Gamma \vdash A, \Delta \quad \Gamma \vdash B, \Delta}{\Gamma \vdash A \land B, \Delta}\;(\texttt{conjR})
\\[6pt]
\frac{A, \Gamma \vdash \Delta \quad B, \Gamma \vdash \Delta}{A \lor B, \Gamma \vdash \Delta}\;(\texttt{disjL})
&\qquad
\frac{\Gamma \vdash A, B, \Delta}{\Gamma \vdash A \lor B, \Delta}\;(\texttt{disjR})
\\[6pt]
\frac{\Gamma \vdash A, \Delta \quad B, \Gamma \vdash \Delta}{A \to B, \Gamma \vdash \Delta}\;(\texttt{implL})
&\qquad
\frac{A, \Gamma \vdash B, \Delta}{\Gamma \vdash A \to B, \Delta}\;(\texttt{implR})
\\[6pt]
\frac{\Gamma \vdash A, \Delta \quad A, \Gamma \vdash \Delta}{\Gamma \vdash \Delta}&\;\;(\texttt{cut},\ |A| < c).
\end{align*}
We define unbounded cut-free provability $\mathrm{Provable}(\Gamma, \Delta) := \exists h,\;\mathrm{DerivC}\,0\,h\,\Gamma\,\Delta$ and provability with cut $\mathrm{ProvableWithCut}(\Gamma, \Delta) := \exists c\,h,\;\mathrm{DerivC}\,c\,h\,\Gamma\,\Delta$. Using strict inequalities on premise heights makes both height monotonicity (\texttt{height\_mono}) and cut-rank monotonicity (\texttt{cutRank\_mono}) immediate one-line-per-constructor proofs requiring zero Lean axioms.

\section{Structural Rule Admissibility and Inversion Lemmas}

\begin{theorem}[Height- and Cut-Rank-Preserving Exchange, Weakening, and Identity]
For all $c, h \in \mathbb{N}$ and all sequents $\Gamma, \Delta$:
\begin{enumerate}
\item \textbf{Exchange (\texttt{exch\_admissible}, \texttt{exchL}, \texttt{exchR}):} If $\mathrm{DerivC}\,c\,h\,\Gamma\,\Delta$, $\Gamma \sim \Gamma'$, and $\Delta \sim \Delta'$, then $\mathrm{DerivC}\,c\,h\,\Gamma'\,\Delta'$.
\item \textbf{Weakening (\texttt{weakenL}, \texttt{weakenR}, \texttt{weakenL\_list}, \texttt{weakenR\_list}):} Adding any formula (or list of formulas) to $\Gamma$ or $\Delta$ preserves both $c$ and $h$.
\item \textbf{Generalized Identity (\texttt{id\_general}):} If $A \in \Gamma$ and $A \in \Delta$, then $\mathrm{DerivC}\,c\,(2\,\mathrm{rank}(A))\,\Gamma\,\Delta$.
\end{enumerate}
\end{theorem}

\begin{lemma}[Height- and Cut-Rank-Preserving Inversion and $\bot$ Elimination]
All rules of \textbf{G3cp}+\textbf{cut} are invertible without increasing cut-rank $c$ or height $h$:
\begin{itemize}
\item $\mathrm{DerivC}\,c\,h\,\Gamma\,\Delta$ with $\Delta \sim \bot, \Delta_0$ implies $\mathrm{DerivC}\,c\,h\,\Gamma\,\Delta_0$ (\texttt{bot\_right\_elim}).
\item $\Gamma \sim A \land B, \Gamma_0$ implies $\mathrm{DerivC}\,c\,h\,(A, B, \Gamma_0)\,\Delta$ (\texttt{inv\_conjL}).
\item $\Delta \sim A \land B, \Delta_0$ implies both $\mathrm{DerivC}\,c\,h\,\Gamma\,(A, \Delta_0)$ (\texttt{inv\_conjR\_L}) and $\mathrm{DerivC}\,c\,h\,\Gamma\,(B, \Delta_0)$ (\texttt{inv\_conjR\_R}).
\item $\Gamma \sim A \lor B, \Gamma_0$ implies both $\mathrm{DerivC}\,c\,h\,(A, \Gamma_0)\,\Delta$ (\texttt{inv\_disjL\_L}) and $\mathrm{DerivC}\,c\,h\,(B, \Gamma_0)\,\Delta$ (\texttt{inv\_disjL\_R}).
\item $\Delta \sim A \lor B, \Delta_0$ implies $\mathrm{DerivC}\,c\,h\,\Gamma\,(A, B, \Delta_0)$ (\texttt{inv\_disjR}).
\item $\Gamma \sim A \to B, \Gamma_0$ implies both $\mathrm{DerivC}\,c\,h\,\Gamma_0\,(A, \Delta)$ (\texttt{inv\_implL\_L}) and $\mathrm{DerivC}\,c\,h\,(B, \Gamma_0)\,\Delta$ (\texttt{inv\_implL\_R}).
\item $\Delta \sim A \to B, \Delta_0$ implies $\mathrm{DerivC}\,c\,h\,(A, \Gamma)\,(B, \Delta_0)$ (\texttt{inv\_implR}).
\end{itemize}
\end{lemma}
Each inversion lemma is proved by strong induction on $h$; in the \texttt{cut} case, the cut formula is preserved untouched with the same strict bound $|C| < c$, so inversion holds uniformly for all $c$.

\begin{theorem}[Contraction and Subset Monotonicity]
For all $c, h \in \mathbb{N}$:
\begin{enumerate}
\item \textbf{Contraction (\texttt{contractL}, \texttt{contractR}):} $\mathrm{DerivC}\,c\,h\,(A, A, \Gamma)\,\Delta$ implies $\mathrm{DerivC}\,c\,h\,(A, \Gamma)\,\Delta$, and dually on the right.
\item \textbf{Deduplication (\texttt{contractL\_dedup}, \texttt{contractR\_dedup}):} Replacing $\Gamma$ or $\Delta$ by \texttt{dedupList} preserves $c$ and $h$.
\item \textbf{Subset Monotonicity (\texttt{subset\_admissible}):} If $\mathrm{DerivC}\,c\,h\,\Gamma\,\Delta$, $\Gamma \subseteq \Gamma'$, and $\Delta \subseteq \Delta'$, then $\mathrm{DerivC}\,c\,h\,\Gamma'\,\Delta'$.
\end{enumerate}
\end{theorem}
\begin{proof}
Left and right contraction are proved simultaneously (\texttt{contract\_both}) by strong induction on $h$, because contracting a principal implication $A \to B$ on the left requires right contraction on the first premise $\Gamma \vdash A, A, \Delta$, and contracting $A \to B$ on the right requires both left and right contraction on $A, A, \Gamma \vdash B, B, \Delta$. Subset monotonicity follows by deduplicating both sides, appending the remaining elements via \texttt{subset\_nodup\_exists\_perm\_append} and list weakening, and applying exchange.
\end{proof}

\section{Syntactic Gentzen Hauptsatz (Cut Elimination)}

Because all inversion lemmas, weakening, and contraction are height-preserving and preserve the strict cut-rank bound $c$, compound cut reduction requires no nested height induction at all. Only the atomic-cut case inducts on height.

\begin{lemma}[Atomic and Single-Cut Elimination]
Let $c, h_1, h_2 \in \mathbb{N}$.
\begin{enumerate}
\item \textbf{Atomic Cut (\texttt{atom\_cut\_elim}):} If $\mathrm{DerivC}\,c\,h_1\,\Gamma\,(p, \Delta)$ and $\mathrm{DerivC}\,c\,h_2\,(p, \Gamma)\,\Delta$, then $\mathrm{DerivC}\,c\,(h_1 + h_2)\,\Gamma\,\Delta$.
\item \textbf{Single-Cut Elimination (\texttt{single\_cut\_elim}):} For any formula $A$ with $|A| \le c$, if $\mathrm{DerivC}\,c\,h_1\,\Gamma\,(A, \Delta)$ and $\mathrm{DerivC}\,c\,h_2\,(A, \Gamma)\,\Delta$, then $\mathrm{DerivC}\,c\,(h_1 + h_2 + 2)\,\Gamma\,\Delta$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), we generalize to $\Delta_0 \sim p, \Delta$ and induct strongly on $h_1$. If the left derivation ends in \texttt{axAtom} with $p$ principal, then $p \in \Gamma$ and \texttt{contractL\_mem} eliminates the duplicate $p$ from the right premise. In every logical rule, $p$ cannot be principal, so we invert the right premise with the matching height-preserving inversion lemma, apply the induction hypothesis, and re-apply the rule. In the \texttt{cut} case on $C$ with $|C| < c$, we weaken the right premise by $C$, apply the induction hypothesis twice, and re-apply \texttt{cut} on $C$.

For~(2), we case-split on $A$. If $A = p$ we use~(1); if $A = \bot$ we apply \texttt{bot\_right\_elim}. If $A = X \land Y$, then $|X|, |Y| < |A| \le c$; applying \texttt{inv\_conjR\_L} and \texttt{inv\_conjR\_R} to the left premise and \texttt{inv\_conjL} to the right premise yields $\Gamma \vdash X, \Delta$, $\Gamma \vdash Y, \Delta$, and $X, Y, \Gamma \vdash \Delta$. Weakening the second premise with $X$, cutting on $Y$ (producing $X, \Gamma \vdash \Delta$ at height $\max(h_1, h_2) + 1$), and cutting on $X$ yields $\Gamma \vdash \Delta$ at height $\max(h_1, h_2) + 2 \le h_1 + h_2 + 2$ with all cuts strictly below $c$. The cases $A = X \lor Y$ and $A = X \to Y$ are analogous.
\end{proof}

\begin{theorem}[Gentzen's Hauptsatz]
Define the iterated base-4 exponential height bound $\mathrm{iter}_4(0, h) := h$ and $\mathrm{iter}_4(c + 1, h) := \mathrm{iter}_4(c, 4^h)$ (\texttt{iter4}).
\begin{enumerate}
\item \textbf{Single-Step Cut-Rank Reduction (\texttt{cut\_rank\_reduce}):} $\mathrm{DerivC}\,(c + 1)\,h\,\Gamma\,\Delta \implies \mathrm{DerivC}\,c\,(4^h)\,\Gamma\,\Delta$.
\item \textbf{Full Cut Elimination (\texttt{cut\_elim}):} $\mathrm{DerivC}\,c\,h\,\Gamma\,\Delta \implies \mathrm{DerivC}\,0\,(\mathrm{iter}_4(c, h))\,\Gamma\,\Delta$.
\item \textbf{Equivalence (\texttt{cut\_elim\_iff}):} $\mathrm{ProvableWithCut}(\Gamma, \Delta) \iff \mathrm{Provable}(\Gamma, \Delta)$.
\item \textbf{Cut Admissibility} (\texttt{cut\_admissible\_cutFree}, \texttt{mult\_cut\_admissible}): For cut-free premises $\mathrm{DerivC}\,0\,h_1\,\Gamma_1\,(A, \Delta_1)$ and $\mathrm{DerivC}\,0\,h_2\,(A, \Gamma_2)\,\Delta_2$, there is a cut-free derivation
\[
\mathrm{DerivC}\,0\,(\mathrm{iter}_4(|A|, h_1 + h_2 + 2))\,(\Gamma_1 \mathbin{+\!+} \Gamma_2)\,(\Delta_1 \mathbin{+\!+} \Delta_2).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
In \texttt{cut\_rank\_reduce}, we induct on the derivation. Every non-cut rule preserves height monotonicity via $4^a < 4^b$ for $a < b$. At a \texttt{cut} node with premises of height $h_1, h_2 < h$ and cut formula $|A| < c + 1$ (so $|A| \le c$), the induction hypothesis produces cut-rank-$c$ derivations of heights $4^{h_1}$ and $4^{h_2}$; applying \texttt{single\_cut\_elim} yields height $4^{h_1} + 4^{h_2} + 2 \le 2 \cdot 4^{h-1} + 2 \le 4 \cdot 4^{h-1} = 4^h$ (\texttt{pow4\_cut\_bound}). Iterating on $c$ yields \texttt{cut\_elim}.
\end{proof}

\section{Subformula Property and Syntactic Consistency}

We define an inductive family \texttt{SubformulaDeriv S h Gamma Delta : Prop} mirroring the cut-free rules of \textbf{G3cp} while recording that every formula appearing in every sequent belongs to the allowed list $S$.

\begin{corollary}[Subformula Property and Consistency]
\begin{enumerate}
\item \textbf{Subformula Property (\texttt{subformula\_property}):} Every derivation $\mathrm{DerivC}\,c\,h\,\Gamma\,\Delta$ yields a cut-free subformula derivation
\[
\mathrm{SubformulaDeriv}\,(\mathrm{listSubformulas}(\Gamma \mathbin{+\!+} \Delta))\,(\mathrm{iter}_4(c, h))\,\Gamma\,\Delta.
\]
\item \textbf{Pure-Atom Sharing (\texttt{deriv\_atoms\_only\_mem}):} If all formulas in $\Gamma$ and $\Delta$ are atoms and $\mathrm{DerivC}\,c\,h\,\Gamma\,\Delta$, then there exists an atom $p$ with $p \in \Gamma$ and $p \in \Delta$.
\item \textbf{Syntactic Consistency} (\texttt{g3cp\_consistent}, \texttt{bot\_not\_provable}, \texttt{atom\_not\_provable}): For all $c, h, p \in \mathbb{N}$, none of $\emptyset \vdash \emptyset$, $\emptyset \vdash \bot$, or $\emptyset \vdash p$ is derivable in \textbf{G3cp}+\textbf{cut}.
\end{enumerate}
\end{corollary}

\section{Boolean Semantics, Soundness, Completeness, and Decidability}

For a Boolean valuation $v : \mathbb{N} \to \mathbb{B}$, define \texttt{eval v} recursively by standard truth tables ($\bot \mapsto \mathrm{false}$, $A \land B \mapsto v(A) \mathbin{\&\&} v(B)$, $A \lor B \mapsto v(A) \mathbin{\|} v(B)$, $A \to B \mapsto (\neg v(A)) \mathbin{\|} v(B)$). A valuation satisfies $\Gamma \vdash \Delta$ (\texttt{satisfies}) if whenever every $A \in \Gamma$ evaluates to $\mathrm{true}$, some $B \in \Delta$ evaluates to $\mathrm{true}$; a sequent is \emph{valid} (\texttt{valid}) if satisfied by every valuation.

\begin{theorem}[Soundness, Constructive Completeness, and Decidability]
\begin{enumerate}
\item \textbf{Soundness (\texttt{soundness}, \texttt{soundness\_cutFree}):} Every $\mathrm{DerivC}\,c\,h\,\Gamma\,\Delta$ satisfies $\mathrm{valid}(\Gamma, \Delta)$ (proved using only \texttt{propext}).
\item \textbf{Bounded Completeness (\texttt{completeness\_bounded}):} If $\mathrm{valid}(\Gamma, \Delta)$, then
\[
\mathrm{DerivC}\,0\,(\mathrm{listCost}(\Gamma) + \mathrm{listCost}(\Delta))\,\Gamma\,\Delta.
\]
\item \textbf{Semantic Equivalence (\texttt{g3cp\_iff\_valid}, \texttt{g3cp\_cut\_iff\_valid}):}
\[
\mathrm{Provable}(\Gamma, \Delta) \iff \mathrm{valid}(\Gamma, \Delta) \iff \mathrm{ProvableWithCut}(\Gamma, \Delta).
\]
\item \textbf{Decidability (\texttt{isProvable\_iff}):} Evaluating \texttt{satisfiesBool} over all valuations on the deduplicated variables of $\Gamma \mathbin{+\!+} \Delta$ defines a computable Boolean procedure \texttt{isProvable} satisfying $\mathrm{isProvable}(\Gamma, \Delta) = \mathrm{true} \iff \mathrm{Provable}(\Gamma, \Delta)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Completeness proceeds by strong induction on $n = \mathrm{listCost}(\Gamma) + \mathrm{listCost}(\Delta)$. An auxiliary decomposition \texttt{extractCompound} either extracts a compound formula from $\Gamma$ or $\Delta$ (whose corresponding \textbf{G3cp} premise(s) remain valid with strictly smaller connective cost) or certifies that every formula in $\Gamma$ and $\Delta$ is an atom or $\bot$. In the base case, if $\bot \in \Gamma$ we conclude by \texttt{axBot}; otherwise, evaluating the canonical valuation $v(p) := \mathrm{decide}(\mathrm{atom}\,p \in \Gamma)$ forces some atom $p$ to appear in both $\Gamma$ and $\Delta$, closing by \texttt{axAtom}.
\end{proof}

Finally, Section~10 of \texttt{SequentCutElim.lean} verifies derived negation rules (\texttt{negL}, \texttt{negR}), classic tautologies (\texttt{provable\_lem}, \texttt{provable\_peirce}, \texttt{provable\_dne}, \texttt{provable\_contrapos}, \texttt{provable\_demorgan\_conj}, \texttt{provable\_demorgan\_disj}), and a worked example (\texttt{cut\_example\_elim}) applying \texttt{subformula\_property} to eliminate a compound cut on $p \land q$.

\section{Lean 4 Verification and Axiom Audit}

All definitions and theorems in \texttt{SequentCutElim.lean} (2{,}130 lines, 98{,}338 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 39 \texttt{\#print axioms} audit entries recorded verbatim in \texttt{anc/verification.log}.

\begingroup
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}lll@{}}
\toprule
Result & Lean Declaration (\texttt{SequentCutElim.*}) & Verified Axioms \\
\midrule
\endfirsthead
\toprule
Result & Lean Declaration (\texttt{SequentCutElim.*}) & Verified Axioms \\
\midrule
\endhead
\bottomrule
\endfoot
Size--cost identity & \texttt{Formula.size\_eq\_two\_cost\_succ} & \texttt{propext, Classical.choice, Quot.sound} \\
Subformula transitivity & \texttt{Formula.subformulas\_trans} & \texttt{propext} \\
Height monotonicity & \texttt{height\_mono} & (none) \\
Cut-rank monotonicity & \texttt{cutRank\_mono} & (none) \\
Exchange admissibility & \texttt{exch\_admissible} & \texttt{propext} \\
Left weakening & \texttt{weakenL} & \texttt{propext} \\
Right weakening & \texttt{weakenR} & \texttt{propext} \\
Generalized identity $A \vdash A$ & \texttt{id\_general} & \texttt{propext, Classical.choice, Quot.sound} \\
Right-$\bot$ elimination & \texttt{bot\_right\_elim} & \texttt{propext, Classical.choice, Quot.sound} \\
Inversion $\land L$ & \texttt{inv\_conjL} & \texttt{propext, Classical.choice, Quot.sound} \\
Inversion $\land R_1$ & \texttt{inv\_conjR\_L} & \texttt{propext, Classical.choice, Quot.sound} \\
Inversion $\land R_2$ & \texttt{inv\_conjR\_R} & \texttt{propext, Classical.choice, Quot.sound} \\
Inversion $\lor L_1$ & \texttt{inv\_disjL\_L} & \texttt{propext, Classical.choice, Quot.sound} \\
Inversion $\lor L_2$ & \texttt{inv\_disjL\_R} & \texttt{propext, Classical.choice, Quot.sound} \\
Inversion $\lor R$ & \texttt{inv\_disjR} & \texttt{propext, Classical.choice, Quot.sound} \\
Inversion $\to L_1$ & \texttt{inv\_implL\_L} & \texttt{propext, Classical.choice, Quot.sound} \\
Inversion $\to L_2$ & \texttt{inv\_implL\_R} & \texttt{propext, Classical.choice, Quot.sound} \\
Inversion $\to R$ & \texttt{inv\_implR} & \texttt{propext, Classical.choice, Quot.sound} \\
Left contraction & \texttt{contractL} & \texttt{propext, Classical.choice, Quot.sound} \\
Right contraction & \texttt{contractR} & \texttt{propext, Classical.choice, Quot.sound} \\
Subset monotonicity & \texttt{subset\_admissible} & \texttt{propext, Classical.choice, Quot.sound} \\
Atomic cut elimination & \texttt{atom\_cut\_elim} & \texttt{propext, Classical.choice, Quot.sound} \\
Single-cut elimination & \texttt{single\_cut\_elim} & \texttt{propext, Classical.choice, Quot.sound} \\
Cut-rank reduction ($4^h$) & \texttt{cut\_rank\_reduce} & \texttt{propext, Classical.choice, Quot.sound} \\
Gentzen Hauptsatz & \texttt{cut\_elim} & \texttt{propext, Classical.choice, Quot.sound} \\
Cut-free equivalence & \texttt{cut\_elim\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicative cut admissibility & \texttt{mult\_cut\_admissible} & \texttt{propext, Classical.choice, Quot.sound} \\
Subformula property & \texttt{subformula\_property} & \texttt{propext, Classical.choice, Quot.sound} \\
Pure-atom sharing & \texttt{deriv\_atoms\_only\_mem} & \texttt{propext, Classical.choice, Quot.sound} \\
Syntactic consistency & \texttt{g3cp\_consistent} & \texttt{propext, Classical.choice, Quot.sound} \\
Unprovability of $\bot$ & \texttt{bot\_not\_provable} & \texttt{propext, Classical.choice, Quot.sound} \\
Soundness (\textbf{G3cp}+\textbf{cut}) & \texttt{soundness} & \texttt{propext} \\
Bounded completeness & \texttt{completeness\_bounded} & \texttt{propext, Classical.choice, Quot.sound} \\
Cut-free iff valid & \texttt{g3cp\_iff\_valid} & \texttt{propext, Classical.choice, Quot.sound} \\
Cut iff valid & \texttt{g3cp\_cut\_iff\_valid} & \texttt{propext, Classical.choice, Quot.sound} \\
Decision procedure correctness & \texttt{isProvable\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Excluded middle & \texttt{provable\_lem} & \texttt{propext, Classical.choice, Quot.sound} \\
Peirce's law & \texttt{provable\_peirce} & \texttt{propext, Classical.choice, Quot.sound} \\
Worked cut-elimination example & \texttt{cut\_example\_elim} & \texttt{propext, Classical.choice, Quot.sound} \\
\caption{Complete 39-declaration Lean~4.37.1 kernel axiom audit of \texttt{SequentCutElim.lean} (verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{longtable}
\endgroup

\paragraph{AI Disclosure.} Both the Lean~4 formalization (\texttt{SequentCutElim.lean}) and this LaTeX manuscript (\texttt{main.tex}) were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full transcript in \texttt{anc/verification.log}). No human author is claimed.


\begin{thebibliography}{9}
\bibitem{gentzen1935}
G.~Gentzen, ``Untersuchungen \"uber das logische Schlie\ss en I, II,'' \emph{Mathematische Zeitschrift}, vol.~39, pp.~176--210 and 405--431, 1935.
\bibitem{troelstra2000}
A.~S. Troelstra and H.~Schwichtenberg, \emph{Basic Proof Theory}, 2nd ed., Cambridge Tracts in Theoretical Computer Science, vol.~43, Cambridge University Press, 2000.
\bibitem{negri2001}
S.~Negri and J.~von Plato, \emph{Structural Proof Theory}, Cambridge University Press, 2001.
\bibitem{moura2021}
L.~de Moura and S.~Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}